\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[width=6.25in,height=9.1in,footskip=29pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,66,116}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A log N / log log N lower bound for the mean length of finite Pierce expansions},
  pdfauthor={Jason Davies},
  pdfsubject={A uniform lower bound and a distribution theorem for the digit count},
  pdfkeywords={Pierce expansions, iterated remainders, rational numbers, Fourier analysis}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\cK}{\mathcal K}
\newcommand{\one}{\boldsymbol 1}
\newcommand{\ph}{\varphi}
\newcommand{\art}[2]{\href{#1}{\emph{#2}}}
\title{A $\log N/\log\log N$ lower bound\\for the mean length of finite Pierce expansions}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\texttt{jason@jasondavies.com}}}}
\date{14 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Iterate $m\mapsto N\bmod m$ until zero. The number of divisions
is the length of the Pierce expansion of $m/N$. For every
sufficiently large $N$, the mean over $1\le m\le N$ is at least
$(\log N)/(100\log\log N)$, improving Ahn's bound of order
$\sqrt{\log N}$. For $1\le j\le(\log N)/(100\log\log N)$
the proportion of lengths at most $j$ is $O(e^{-c(\log N)/j})$
for an absolute $c>0$. Both bounds also hold for coprime
numerators. We compare digit counts on the rational grid with sums
of independent Bernoulli variables, keeping track of the gcd
of the digit product with $N$. We replace the digits in one
interval at a time and use Fourier estimates to control the
distribution of the numerator at the end of the next interval.
\end{abstract}

\section{Introduction}

For integers $1\le m\le N$ put $m_0=m$ and, while $m_{i-1}>0$, set
\begin{equation}\label{eq:division}
        a_i=\lfloor N/m_{i-1}\rfloor,\qquad m_i=N-a_i m_{i-1}.
\end{equation}
Let $\ell_N(m)$ be the first $i$ with $m_i=0$, so the length
counts the final division. The digits increase strictly, since
$m_i<m_{i-1}$ gives $(a_i+1)m_i<N$.
Solving \eqref{eq:division} backwards gives the finite Pierce expansion
\[
              \frac mN=\sum_{i=1}^{\ell_N(m)}
                         \frac{(-1)^{i-1}}{a_1\cdots a_i}.
\]
We fix $N$ and average over the numerator, writing
\[
       Q(N)=\frac1N\sum_{m=1}^N\ell_N(m),\qquad
       L=\log N,\qquad S=\log L .
\]
All logarithms are natural.

\begin{theorem}\label{thm:main}
For every sufficiently large integer $N$,
\[
                     Q(N)\ge\frac{\log N}{100\log\log N}.
\]
Moreover, for some absolute $c>0$,
\begin{equation}\label{eq:main}
 \frac1N\#\{1\le m\le N:\ell_N(m)\le j\}
          \ll \exp(-c L/j)\qquad(1\le j\le L/(100 S)).
\end{equation}
Both bounds also hold when $m$ is uniform over the numerators coprime to $N$.
\end{theorem}

Erd\H{o}s and Shallit \cite[Theorem 7 and p.~44]{ES} proved
$Q(N)\gg\log\log N$ and suggested that $Q(N)\gg\log N$.
The latter question remains open. For the \emph{maximum} length,
Ke\v{s}elj \cite[Theorem 3]{Keselj} and Chase and Pandey
\cite[Theorem 1.2]{CP} proved lower bounds of order $L/S$.
Theorem~\ref{thm:main} reaches this scale for almost all
numerators at every sufficiently large denominator.

Ahn \cite[Theorems 1.1 and 1.2]{Ahn} proved
$Q(N)\ge\sqrt{2L}-3L^{1/4}-11$. For $0<a<\sqrt2$ the same paper
shows that the proportion of lengths below $a\sqrt L$ decays
exponentially in $\sqrt L$. Estimate \eqref{eq:main} gives this
decay for every fixed $a>0$. More generally, for any $B>0$ the
proportion below $c_B L/S$ is $O_B(L^{-B})$ if $c_B>0$ is
sufficiently small.

\subsection{Which digit statistics can be compared?}

The \emph{full grid} consists of the fractions $m/N$, $1\le m\le N$.
The \emph{coprime grid} restricts to $(m,N)=1$. Give each grid
uniform measure. Under the comparison law $\Pr_*$, select each
integer $a\ge1$ independently with probability $1/(a+1)$.
Shallit \cite[Theorems 14 and 15]{Shallit} showed that
the Pierce digits of a uniform real input in $(0,1)$ have this law.
Section~\ref{sec:words} gives the finite calculation.

Under any of these laws, the digits below an integer $X\ge2$
form an increasing list $u$, which we call a \emph{word}. Write
$P_u$ for its product, with $P_\varnothing=1$. Under $\Pr_*$
the probability of $u$ is $1/(XP_u)$ by telescoping.

At $\log X\asymp L/S$ the word law on either grid has total
variation distance $1-o(1)$ from the independent law. Each
grid supports at most $N$ words, yet \emph{any} $N$ words have
total probability $o(1)$ under $\Pr_*$. Indeed, by
a Chernoff bound, with probability tending to one at least
$(\log X)/5$ digits lie in $[\sqrt X,X)$. Each such word has
probability at most $\exp(-(\log X)^2/10)$.

For the mean bound it suffices to compare $J(X)=|u|$, since
$\ell_N(m)\ge J(X)$. We retain a finer record
$\mathcal R_X=(\mathbf J_D(X),G(X))$. For a fixed integer $D\ge2$,
the vector $\mathbf J_D(X)$ counts digits in each nonempty cell
\[
               [D^i,D^{i+1})\cap[1,X),\qquad i\ge0.
\]
We keep $G(X)=(N,P_u)$ because we can continue the algorithm
with denominator $N/G(X)$ (Section~\ref{sec:words}). We write $(a,b)$
and $[a,b]$ for gcd and lcm.
In what follows we use the sum of absolute differences of atom
masses, twice the total variation distance.

\begin{theorem}\label{thm:comparison}
There exist an integer $D\ge2$ and an absolute $c_0>0$ with
the following property. For all sufficiently large $N$ and
integers $2\le X\le\exp(L/(96S))$, put $x=\log X$. On either
grid the law of $\mathcal R_X$ is within $O(e^{-c_0L/x})$
of its law under $\Pr_*$. The probability that the last digit
is below $X$ is also $O(e^{-c_0L/x})$.

On the full grid the comparison holds jointly with $(m,N)$.
In the comparison law, draw $m$ uniformly from $1,\ldots,N$
independently of the digits.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:comparison}]
We prove the tail estimate up to $L/(99S)$ to leave room
for the mean bound. Under $\Pr_*$ the count has mean
$\nu=\log X+O(1)$ and $\E_* e^{vJ(X)}\le\exp((e^v-1)\nu)$
for real $v$. Taking $v=\log 0.99$ gives
$\Pr_*(J(X)\le j)\ll e^{-x/20000}$ for $x=\log X\ge1.02j$.

For $\sqrt L/4\le j\le L/(99S)$ take $X=\lceil\exp(1.02j)\rceil$.
Then $x\le L/(96S)$ for large $N$. Since $J(X)$ is the sum of
the cell counts, Theorem~\ref{thm:comparison} bounds the fraction
of lengths at most $j$ on either grid by
\[
            O(e^{-x/20000}+e^{-c_0 L/x})=O(e^{-cL/j}),
\]
where $x\asymp j$ and $j^2\ge L/16$.

For $1\le j<\sqrt L/4$, take $X=\lceil\exp(L/(4j))\rceil$.
Then $x\ge4j$ and $X^{j+1}\le N$. If $\ell_N(m)\le j$, the word $u$
below $X$ has at most $j$ digits and leaves a remainder ratio
in $[0,1/X]$, including zero at termination.
Applying the inverse maps of \eqref{eq:division} to this closed
interval gives an interval of length $1/(XP_u)$, containing at most
\[
                    N/(XP_u)+1\le 2N/(XP_u)
\]
grid points, since $XP_u\le X^{j+1}$. Summing gives an exceptional
fraction at most $2\Pr_*(J(X)\le j)\ll e^{-L/(80000j)}$.

On restricting to coprime numerators we lose at most a factor
$N/\ph(N)\ll S$ by \eqref{eq:mertens}, where $\ph$ is Euler's
totient. Since $L/j\ge99S$, decreasing $c$ absorbs this factor.
Thus on either grid all but a proportion $o(1)$ of lengths
exceed $\lfloor L/(99S)\rfloor$. The mean is therefore at
least $(1-o(1))L/(99S)$.
\end{proof}

\smallskip\noindent\emph{A normal limit.}
On either grid,
\begin{equation}\label{eq:clt}
             \frac{J(X)-\log X}{\sqrt{\log X}}
                         \ \Longrightarrow\ \mathcal N(0,1)
\end{equation}
as $X\to\infty$ in the range of Theorem~\ref{thm:comparison}.
Indeed, put $y=t/\sqrt{x}$ for fixed $t\in\mathbb R$. The independent
characteristic function is
\[
   e^{-ixy}\prod_{1\le a<X}(1+z_a),\qquad
   z_a=\frac{e^{iy}-1}{a+1}.
\]
Replacing $1+z_a$ by $e^{z_a}$ costs $O(\sum_a|z_a|^2)=O(y^2)$
in total, since both have modulus at most one. The resulting
exponent is $-ixy+(x+O(1))(e^{iy}-1)=-t^2/2+o(1)$.
Theorem~\ref{thm:comparison} changes the characteristic function
by $o(1)$, so L\'evy's continuity theorem gives \eqref{eq:clt}.

\smallskip\noindent\emph{One coupling for all smaller cutoffs.}
Fix $B>0$ and take $x\le b_B L/S$ with $b_B>0$
sufficiently small. Couple the two records by matching their
common mass at each value, then sample the digits conditionally
on each record. The records agree except with probability
$O_B(L^{-B})$. Each independent cell count has mean at most
$1+\log D$, so its upper tail at $k>1+\log D$ is at most
$(e(1+\log D)/k)^k$. Taking $k$ a sufficiently large multiple
of $S/\log S$ and summing over $O(L)$ cells gives
\[
         \sup_{2\le Z\le X}|J_{\rm grid}(Z)-J_*(Z)|
                     \ll_B S/\log S
\]
except with probability $O_B(L^{-B})$. When the records agree,
only a cell cut by $Z$ can contribute to the discrepancy,
which is bounded by its common count.

These estimates leave open the upper bound for the mean, since
they control neither the length beyond $X$ nor the contribution
of rare long expansions.

\subsection{Moving the junction between two intervals}\label{sec:junction}

We replace an initial segment of the digits by independent
selections. Each replacement compares two experiments on
$[A,C)$ with a junction at $A<Y<C$.
\begin{enumerate}
\item Run the algorithm on $[A,C)$ from the entering grid.
\item Draw independent digits on $[A,Y)$. Divide the denominator
by its gcd with their product. Start afresh on the resulting
grid at $Y$ and run the algorithm on $[Y,C)$.
\end{enumerate}
In both experiments record the cell counts, total factor
removed and numerator at $C$. The last two determine the
continuation, so appending the steps on $[C,X)$ cannot
increase the distance.

The next comparison starts at $Y$ and moves the junction to
$Y'$. Its right endpoint $C'$ may even be smaller than $C$.
These overlapping intervals let us advance by a single cell
while using many digits after each junction to reduce the
effect of resampling the numerator.

For a fixed word the possible final numerators lie in one residue
class. Section~\ref{sec:words} represents these classes by
periodic densities. At $Y$ the difference between the experiments
is each density minus its mean. We estimate how much of this
difference survives to $C$.
Proposition~\ref{prop:ordered} gives decay $(3/4)^j$ in the
number $j$ of subsequent digits, with a polynomial factor in
$\log C$ for the later comparisons. Three estimates drive the proof.
\begin{itemize}
\item At small Fourier conductors a sieve gives a matrix on
divisors whose iterates are controlled by Ramanujan sums.
\item At large conductors we average two successive digits.
For a small gcd of the last digit with the output conductor,
multiplicative characters give cancellation. For large gcds
distinct last digits force different additive phases.
\item For equal last digits we iterate an inner product identity
over the whole common ending, summing over the possible removed
factors only once.
\end{itemize}
Section~\ref{sec:reverse} handles the initial digits by counting
predecessors. Section~\ref{sec:transfer} returns to the grid.
Here the scale $L/S$ arises from two constraints. We need about
$S$ digits after each later junction to offset the polynomial
factor and sum the errors. Near $C$ these digits contribute about
$S\log C$ to the log of the word product. Counting the residue
classes on the grid requires this to stay below a small multiple
of $L$.

\section{Words and residue classes}\label{sec:words}

\subsection{Inversion}

For integers $1\le A<C$, start at $x\in(0,1/A)$ and apply
$x\mapsto1-ax$, $a=\lfloor1/x\rfloor$, while $x>1/C$.
The digits form a word on $[A,C)$. Call the output at cutoff
$C$ \emph{open} if the remaining ratio lies in $(0,1/C)$.

Every word $u$ and open output determine a unique input.
Apply $y\mapsto(1-y)/a$ in reverse digit order, using
\[
       0<y<1/(a+1)\quad\Longrightarrow\quad
             1/(a+1)<(1-y)/a<1/a .
\]
The output is then open at every intermediate integer cutoff
$Y$. The ratio there is either below $1/a$ for the next digit
$a\ge Y$ or already in $(0,1/C)$. Only finitely many inputs
give an endpoint. The inverse maps contract lengths by $1/P_u$
in total, so a uniform input in $(0,1/A)$ gives $u$ probability
\begin{equation}\label{eq:law}
                     p_{A,C}(u)=\frac{A}{C P_u}.
\end{equation}
Under $\Pr_*$ the empty word has probability
$\prod_{A\le a<C}a/(a+1)=A/C$. Including $a$ multiplies
the probability by $1/a$, giving the same law.

For a fixed word $u$ the forward map is
$x\mapsto C_u+(-1)^{|u|}P_u x$ with integer constant term $C_u$. For a rational input $m/n$ we
update the numerator and denominator at each digit $a$ by
\begin{equation}\label{eq:update}
       h=(a,n),\qquad b=a/h,\qquad n'=n/h,\qquad m'=n'-bm .
\end{equation}
Then $m'/n'=1-am/n$. We divide out only factors supplied
by the digits. For example, the digits $2,5$ send $(12,30)$
to $(3,15)$ and then to $(0,3)$, even though $3/15=1/5$.
Over a word $u$ the product of the $h$'s is $H_u=(n,P_u)$,
as one sees prime by prime. Thus the final numerator $m_u$
is the ordinary remainder divided by $H_u$. Writing
$n_u=n/H_u$ and $B_u=P_u/H_u$, we obtain
\begin{equation}\label{eq:endpoint}
         (B_u,n_u)=1,\qquad m_u=n_u C_u+(-1)^{|u|}B_um.
\end{equation}
The open output numerators are precisely the integers satisfying
\begin{equation}\label{eq:grid}
            0<m_u<n_u/C,\qquad m_u\equiv n_u C_u\pmod{B_u}.
\end{equation}
Each such numerator has a unique preimage $0<m<n/A$.
Equation~\eqref{eq:endpoint} gives an integer preimage,
inversion gives the digits, and \eqref{eq:update} preserves
integrality.

\subsection{The residue calculation}

We encode \eqref{eq:grid} by a periodic function on $\mathbb Z$,
which we call a \emph{residue density}. Densities may be complex.
Write $\E f$ for the mean over a period (the \emph{mass} of $f$)
and $\langle f,g\rangle=\E(\overline f g)$, using any common
period. A single class of mass one has density
\[
                 \rho_{M,z}(x)=M\one_{x\equiv z\bmod M}.
\]
By the Chinese remainder theorem,
$\langle\rho_{M,z},\rho_{M',z'}\rangle
=(M,M')\one_{(M,M')\mid z-z'}$.

Call $f$ \emph{admissible at $n$} if it has a period coprime
to $n$. We can then evaluate $f(m/n)$ by inverting $n$ modulo
that period. With $b,h,n'$ as in \eqref{eq:update}, define
\begin{equation}\label{eq:rho}
           T_{a,n}\rho_{M,z}=\rho_{Mb,\,1-az},\qquad (M,n)=1,
\end{equation}
and extend linearly. To see that the definition is independent
of the period, refine $M$ to $kM$ with $(k,n)=1$. The input
class is the average of $\rho_{kM,z+jM}$ for $0\le j<k$.
Their images refine the output class in the same way, since
$aM=hbM$ and $(h,k)=1$. Any two admissible periods have an
admissible common multiple. The update preserves mass and
positivity, and its output is admissible at $n'$.

Composing along $u$ with the successive denominators gives
\begin{equation}\label{eq:class}
      T_{u,n}\rho_{M,z}
        =\rho_{M B_u,\,C_u+(-1)^{|u|}P_u z}.
\end{equation}
Starting with the constant density $\one$ gives precisely the
class of $m_u/n_u$ in \eqref{eq:grid}.

\begin{lemma}\label{lem:overlap}
For densities $f_i$ admissible at $n_i$ and a word $u$, put
$t_i=(n_i,P_u)$ for $i=1,2$. Then
\begin{equation}\label{eq:overlap}
 \langle T_{u,n_1} f_1,T_{u,n_2} f_2\rangle
            =\frac{P_u}{[t_1,t_2]}\langle f_1,f_2\rangle .
\end{equation}
\end{lemma}
\begin{proof}
It suffices to take $\rho_{M_i,z_i}$ with
$(M_i,n_i)=1$. The output moduli have gcd
\[
      (M_1P_u/t_1,M_2P_u/t_2)
                  =\frac{P_u}{[t_1,t_2]}(M_1,M_2).
\]
To check this prime by prime, if a prime divides either $t_i$,
choose $i$ where its exponent is largest. Then $M_i$ is a unit.
The output residues differ by $\pm P_u(z_1-z_2)$. Since
$([t_1,t_2],(M_1,M_2))=1$, compatibility is equivalent to
$(M_1,M_2)\mid z_1-z_2$, as at the input.
\end{proof}

The factor $1/[t_1,t_2]$ is the probability that both $t_i$ divide
one uniform residue. We use this observation in
Section~\ref{sec:ending}.

\subsection{Fourier coordinates}

Write $e(x)=\exp(2\pi i x)$ and $U_d=(\mathbb Z/d\mathbb Z)^\times$,
with $U_1$ a singleton. Group the Fourier coefficients by the
reduced denominator $d$ of the frequency, called its \emph{conductor}.
The coefficients and Parseval's identity take the form
\[
 f_d(x)=\E_y f(y)e(-xy/d)\quad(x\in U_d),\qquad
 \|f\|_2^2=\sum_d\sum_{x\in U_d}|f_d(x)|^2 .
\]
Thus we use counting measure on each $U_d$. Admissibility at $n$
means support on $(d,n)=1$. For $T_a=T_{a,1}$, substitution gives
\begin{equation}\label{eq:fourier}
        (T_a f)_d(x)=e(-x/d) f_{d/g}(-(a/g)x),\qquad g=(a,d).
\end{equation}
By Lemma~\ref{lem:overlap}, $\|T_a f\|_2^2=a\|f\|_2^2$.
The lift of functions on $U_{d/g}$ to $U_d$ has norm
$\sqrt{\ph(d)/\ph(d/g)}\le\sqrt g$, since reduction is onto with
equal fibers.

The two gcds play different roles. The factor $h=(a,n)$
changes the denominator from $n$ to $n'$, while $g=(a,d)$
specifies the input conductor $d/g$ for output $d$.
For $T_{a,n}$ keep \eqref{eq:fourier} on the blocks satisfying
\begin{equation}\label{eq:allowed}
        g=(a,d)=(b,d),\qquad (d/g,n)=1,\qquad (d,n')=1,
\end{equation}
and set the others to zero. Indeed $\rho_{M,z}$ has coefficient
$\one_{m\mid M}e(-xz/m)$ at $x\in U_m$. By \eqref{eq:rho} the
output coefficient at $d$ is nonzero exactly when $d\mid Mb$.
At primes dividing $n$ this requires the local part
of $d$ to divide $b$, and at the remaining primes it requires
the local part of $d/g$ to divide $M$. These are precisely
\eqref{eq:allowed} together with $d/g\mid M$, and the phase is
$e(-x(1-az)/d)$ as required.

\subsection{Elementary bounds}

We use the elementary prime sum estimates
\begin{equation}\label{eq:mertens}
 \sum_{p\le x}\frac{\log p}p\ll 1+\log x,\qquad
 \sum_{p\le x}\frac1p=\log\log x+O(1)\qquad(x\ge3).
\end{equation}
The first follows from
$\sum_{p\le x}\lfloor x/p\rfloor\log p\le\log(\lfloor x\rfloor!)$.
For the second, replacing $1/p$ by $p^{-1-1/\log x}$ costs $O(1)$
by the first bound. The resulting sum is at most
$\log\zeta(1+1/\log x)\le\log(1+\log x)$. For the lower bound use
the finite Euler product at one over the primes up to $x$, which
contains the harmonic sum up to $x$. It follows that
\[
       \frac{N}{\ph(N)}\ll S,\qquad
                \sum_{p\mid N}1/p\le\log S+O(1)
\]
by splitting at $L^2$ and bounding the number of larger prime
divisors by $L/\log 2$. For the divisor function $\tau$ we use
\begin{equation}\label{eq:divisors}
 \sum_{d\le e^{10T}}\frac{\tau(d)^b}{d}\le T^{O_b(1)}
 \quad(b\ge1\ \text{fixed}),\qquad
 \max_{d\le e^{10T}}\tau(d)\le\exp(O(T/\log T))
\end{equation}
for large $T$. We will use a more precise form of the first bound.
If $B$ is multiplicative, $B(p)=v+O(p^{-1/2})$ and
$|B(p^e)|\ll(e+1)^{O(1)}$, uniformly in $p,e$, then
\[
        \sum_{d\le e^{10T}}\frac{|B(d)|^2}{d}\ll T^{v^2}
                  \qquad (v\ge0).
\]
The Euler factors are $1+v^2/p+O(p^{-3/2})$, so \eqref{eq:mertens}
gives the claim. Take $B=\tau^{b/2}$ for the first bound in
\eqref{eq:divisors}. For the second, primes up to $\sqrt T$
contribute at most $(1+20T)^{\sqrt T}$ to $\tau(d)$, and there
are at most $20T/\log T$ larger prime factors with multiplicity.

\section{Cancellation for two successive digit averages}\label{sec:two}

We seek cancellation in two successive averages of $T_a$.
The argument depends on the last gcd $g=(a,d)$. For small $g$
we use multiplicative characters (Lemma~\ref{lem:small}).
For large $g$ we separate distinct last digits by additive
phases (Lemma~\ref{lem:distinct}), leaving equal digits for
Section~\ref{sec:many}.

We allow a multiplier of modulus at most one on each block of
\eqref{eq:fourier}. It may depend on $a$ and $d$, but is constant
over $U_d$. In particular we may delete any blocks excluded by
\eqref{eq:allowed}.

\subsection{Digits and conductors at one scale}

Fix a sufficiently small $\xi>0$ and put
$\gamma=\xi^3$, $\rho=\xi^2$. The constants in $O(\xi T)$
and $O(\xi rT)$ are independent of $\xi$. Take $T$ sufficiently
large in terms of $\xi$. We use digits in $[e^{0.9T},e^T]$ and
project all outputs onto conductors at most $\exp(T^{50})$.
In applications the initial conductors are at most $\exp(T^{50}/2)$
and at most $T^{20}$ digits follow. Each step increases the
conductor by a factor at most $e^T$, so the projection has no
effect in this range.

A \emph{bin} is a half-open interval $I=[Y,Y')$ in this range
with integer endpoints and length between $Y e^{-\gamma T}$ and
$8Y e^{-\gamma T}$. In Section~\ref{sec:transfer} the bins refine
the cells of Theorem~\ref{thm:comparison}. Give each bin weights
\[
      p_a=\frac{1/a}{\sum_{b\in I}1/b}\qquad(a\in I).
\]
We restrict to digits satisfying
\begin{equation}\label{eq:good}
 \Omega_{>T^{1/10}}(a)\le \xi T/\log T,\qquad
          \log l\le 0.0005T\quad\text{for every integer }l\ge1
          \text{ with }l^2\mid a,
\end{equation}
where $\Omega_{>z}$ counts prime factors above $z$ with multiplicity.
We keep the original weights after any deletions. Writing $a=l^2s$
with $s$ squarefree gives $a/\operatorname{rad}(a)\le l^2\le e^{0.001T}$,
where $\operatorname{rad}(a)=\prod_{p\mid a}p$. Call any integer
passing the first test \emph{eligible}. We use two bounds.

\smallskip\noindent\emph{Deleted digits.}
The digits failing \eqref{eq:good} have total harmonic weight
$O(e^{-0.02\xi T})$ and $p_a$-mass $O(e^{-0.019\xi T})$ in any bin.
Indeed the Euler product and \eqref{eq:mertens} give
\[
 \sum_{a\le e^T}\frac{T^{\Omega_{>T^{1/10}}(a)/20}}a
       \le \exp(O(T^{1/20}\log T)).
\]
The numerator exceeds $e^{\xi T/20}$ on ineligible digits.
For the second test sum $(1+T)/l^2$ over $l>e^{0.0005T}$.
Normalizing within a bin introduces a factor $O(e^{\gamma T})$.

\smallskip\noindent\emph{Eligible divisors.}
Every $d\le\exp(T^{50})$ has at most $e^{54\xi T}$ eligible
divisors. The primes up to $T^{1/10}$ allow at most
$(1+2T^{50})^{T^{1/10}}$ choices of exponents. List the remaining
prime factors with multiplicity. There are at most $\xi T/\log T$
entries, each with at most $2T^{50}$ choices.

\smallskip\noindent\emph{Bin averages.}
Write $K=\sum_a p_a T_a$ with the above multipliers and exclusions.
Its block $K_{d,g}$ from $d/g$ to $d$ uses the digits with
$(a,d)=g$. Split $K=K^++K^-$ according as
\begin{equation}\label{eq:split}
               g\ge Y e^{-\eta T}\quad\text{or}\quad
               g<Y e^{-\eta T},\qquad \eta=10^{-4}.
\end{equation}
Let $P_{\rm hi}$ project onto the high conductors $d>e^{T/20}$.
The rest are low. For $K$ and its restrictions,
\begin{equation}\label{eq:basic}
       \sum_{d,g}\|K_{d,g} f_{d/g}\|_2^2
             \le e^{O(\xi T)}\|f\|_2^2,\qquad
                   \|K\|_{2\to2}\le e^{30\xi T} .
\end{equation}
Indeed $p_a\ll e^{\gamma T}/Y$ and
$\sum_{a:\,g\mid a}p_a\ll e^{\gamma T}/g$. Cauchy--Schwarz on
the digits and the lift bound in \eqref{eq:fourier} give
\[
 \|K_{d,g} f_{d/g}\|_2^2
 \ll e^{\gamma T}\sum_{a:(a,d)=g}p_a\|f_{d/g}\|_2^2 .
\]
At fixed $d/g,a$ there are at most $\tau(a)$ choices of $g$.
This proves the first bound with factor $e^{\gamma T+o(T)}$.
For the second apply Cauchy--Schwarz over at most $e^{54\xi T}$
eligible divisors $g$ of each $d$.

\subsection{Small gcd in the last step}

\begin{lemma}\label{lem:small}
For two bin averages $K_1,K_2$ at scale $T$ we have
$\|K_2^-P_{\rm hi}K_1\|_{2\to2}\le e^{-cT}$ for some absolute
$c>0$, even if $K_1$ is restricted to either part in \eqref{eq:split}.
\end{lemma}
\begin{proof}
Fix the successive conductors $l\mid m\mid d$, with
$m>e^{T/20}$. Set $g_1=m/l$, $g_2=d/m$. Each convolution
is small outside a sparse set of characters. The additive
phase between them limits how much of the first output can
lie in the second exceptional set.

\smallskip\noindent\emph{Exceptional characters.}
By \eqref{eq:fourier} a block with input conductor $m'$ and
gcd $g$ is a convolution on $U_{m'}$ followed by a lift and an
additive phase. Normalize the lift to be isometric and multiply
the convolution weights by $g$. This leaves a scalar at most
$g^{-1/2}$. On multiplicative characters the rescaled convolution
has eigenvalues of the form
\[
 S(\chi)=\sum_{\substack{v\le Z\\(v,m')=1}}c_v\chi(v),
       \qquad Z=2Y/g,\qquad |c_v|\le e^{O(\gamma T)}/Z .
\]
We have suppressed the unit factor $\chi(-1)$. Each $v=a/g$
inherits \eqref{eq:good}, and the rescaled convolution has norm
at most $e^{O(\gamma T)}$.

Call $\chi$ exceptional if $|S(\chi)|>e^{-\lambda T}$, $\lambda=10^{-7}$.
Suppose $Z\ge e^{\eta T}$ and $n\mid m'$ with $n\ge e^{0.001T}$.
Each coset of the characters pulled back from $U_n$ contains at most
$n^{1/10}$ exceptional characters. Indeed $r=\lceil\log n/\log Z\rceil$
satisfies $rT\le10^4\log n+T\le11000\log n$ and $\log r=O(\log T)$
since $n\le\exp(T^{50})$. By orthogonality on $U_n$ the sum of
$|S|^{2r}$ in the coset is at most
\begin{equation}\label{eq:moment}
      n e^{O(\gamma rT)} Z^{-2r} Z^r (1+Z^r/n)
                         \max_w \tau_r(w).
\end{equation}
Here $w$ ranges over products of $r$ allowed $v$'s and $\tau_r(w)$
counts ordered factorizations into $r$ positive integers. The first
tuple fixes the second product modulo $n$, leaving at most $1+Z^r/n$
choices. The translating character has modulus one. For $p\le T^{1/10}$
the exponent $E=v_p(w)\le rT/\log 2$ admits
\[
 \binom{E+r-1}{r-1}\le\binom{E+r}{r}
 \le \big[(1+E/r)e\big]^r\le(1+4T)^r
\]
allocations for large $T$. By \eqref{eq:good} at most $r\xi T/\log T$
prime factors remain, each with $r$ choices. Thus
$\tau_r(w)\le(1+4T)^{rT^{1/10}}r^{r\xi T/\log T}=e^{O(\xi rT)}$.
Since $Z^r\ge n$, multiplying \eqref{eq:moment} by $e^{2\lambda rT}$
gives at most $2n^{0.0022+O(\xi)}\le n^{1/10}$ for small $\xi$.

The second bin has
$Z\ge e^{\eta T}$ by \eqref{eq:split}, so its nonexceptional
part contributes at most $e^{-\lambda T+O(\gamma T)}$ to the
rescaled norm. We treat the exceptional part in two cases.

\smallskip\noindent\emph{Small first gcd.}
If $g_1<e^{0.001T}$, then $l>e^{0.049T}$ and the same estimate
applies to the first convolution off its exceptional set.
The isometric lift sends normalized characters to normalized
characters. In this basis multiplication by $e(-x/m)$ has
entries of size at most $\sqrt m/\ph(m)$. Indeed the sum of
a character times an additive phase of unit frequency has the
same absolute value at every unit frequency. Additive Parseval,
extending the character by zero, bounds its square by $m$.
The norm between the two sets is therefore at most
\[
          (l^{1/10}m^{1/10})^{1/2}\frac{\sqrt m}{\ph(m)}
                        \le m^{-2/5+o(1)} .
\]

\smallskip\noindent\emph{Large first gcd.}
Suppose $g=g_1\ge e^{0.001T}$. Let $P$ project onto lifts
from $U_l$ to $U_m$, let $D_0$ multiply by $e(-x/m)$ and let
$A_0$ project onto the second exceptional set. The conjugate
projection $Q=D_0 P D_0^*$ averages translations by
\[
       t=1+ul\in\ker(U_m\to U_l),\qquad u\bmod g,
\]
with the added phase $e(ux/g)$. The kernel has size
$h=\ph(m)/\ph(l)\ge\ph(g)$. For a character $\chi$ of $U_m$,
\[
       (Q\chi)(x)=\frac{\chi(x)}h\sum_{u:\,1+ul\in U_m}
                                 \chi(1+ul)e(ux/g).
\]
The sum depends only on $x\bmod g$, so $Q$ preserves the span
of each coset of characters from $U_g$.
The diagonal entry on the normalized $\chi$ is the mean of
$|Q\chi|^2$ on $U_m$. Reduce to $U_g$, extend the sum of
squares to all residues modulo $g$ and apply additive Parseval.
This bounds the entry by $gh/(h^2\ph(g))\le g/\ph(g)^2$.

Each coset contains at most $g^{1/10}$ exceptional characters.
On that coset the positive compression $A_0 Q A_0$ has norm
at most its trace. Hence
\[
        \|A_0 D_0 P\|^2=\|A_0 Q A_0\|
                    \le g^{1/10}\frac{g}{\ph(g)^2}
                    = g^{-9/10+o(1)} .
\]
This handles the second exceptional part for any first convolution.

\smallskip\noindent\emph{Summing the blocks.}
Restoring the scalar factors, either case gives a bound
$e^{-\lambda T/2}/\sqrt{g_1g_2}$ for the product of the two blocks.
The nonnegative matrix with entry $1/\sqrt g$ from $d/g$ to
$d$ for eligible $g\le e^T$ has norm $e^{O(\xi T)}$. Apply
Cauchy--Schwarz over the $e^{O(\xi T)}$ entries of each row,
then sum the squares of the entries in each column using
$\sum_{g\le e^T}1/g\le1+T$. Applying this matrix twice
proves the lemma with $c=\lambda/4$ if $\xi$ is small enough.
\end{proof}

\subsection{A projection estimate}

To separate distinct last digits we will need to detect a
specified phase on each fiber of a reduction map.
For $D\mid m$ and $r\bmod D$ let $\Pi_{m,D}(r)$ project
orthogonally onto functions on $U_m$ of the form
\[
                  e(-rx/m)F(x\bmod m/D).
\]
Adding a multiple of $D$ to $r$ leaves this space unchanged.
For rational $r$ we use its residue modulo $D$, requiring its
denominator to be coprime to $D$. Here $D$ is unrelated to the
cell ratio in Theorem~\ref{thm:comparison}.
The fibers of $U_m\to U_{m/D}$ have size
$h=\ph(m)/\ph(m/D)\ge\ph(D)$. On each fiber these phases are
the restrictions of the $D$ additive characters on all lifts,
up to constant factors. Parseval on all lifts, extending by zero
outside the units, gives
\begin{equation}\label{eq:frame}
        \sum_{r\bmod D}\|\Pi_{m,D}(r)F\|_2^2
                         =\frac D h\|F\|_2^2.
\end{equation}

\begin{lemma}\label{lem:pull}
Let $m=gl$, $(c,l)=1$, and $D\mid m$ be squarefree. Set
$D_1=(D,g)$, $D_2=D/D_1$. For integers $r,q$ with
$(r-q,D_1)=1$ put $s=(r-q)/(cg)\bmod D_2$. For $x\in U_m$ and
a function $f$ on $U_l$ we have
\begin{align}
 &\Pi_{m,D}(r)\big[e(-q\,\cdot/m)f(c\,\cdot)\big](x)
   =e(-qx/m) A(x)\big[\Pi_{l,D_2}(s) f\big](cx),\label{eq:pull}\\
 & A(x)=1\quad(D_1=1),\qquad |A(x)|\le 1/\ph(D_1)
                                        \quad\text{in general}.\notag
\end{align}
Here and below a phase modulo one is taken to be zero.
\end{lemma}
\begin{proof}
For fixed $x$ write each lift of $x\bmod m/D$ uniquely as
\[
            x'=x+\sum_{p\mid D}t_p\,m/p\pmod m,\qquad
                     t_p\bmod p .
\]
The restriction $x'\in U_m$ is separate in each $t_p$. It
excludes one value if $p\parallel m$ and none if $p^2\mid m$.
Projection at $x$ averages the value at $x'$ times $e(r(x'-x)/m)$
over these unit lifts. Removing $e(-qx/m)$ leaves the factors
$e((r-q)t_p/p)$.

For $p\mid D_1$, varying $t_p$ leaves $cx'\bmod l$ unchanged.
Since $p\nmid r-q$, the phase averages to zero over all $p$
values. If one value is excluded, the average has modulus
$1/(p-1)$, even for $p=2$. Multiplying these averages gives $A(x)$.

For $p\mid D_2$ the increment in $cx'$ is $cg t_p\,l/p$.
Here $p\nmid cg$, and $p$ has the same exponent in $m$ and $l$.
Thus the unit lifts map bijectively in these coordinates onto
the unit lifts of $cx\bmod l/D_2$. On them the remaining product
of phases equals $e(s(cx'-cx)/l)$, giving precisely the
projection on the right of \eqref{eq:pull}.
\end{proof}

\begin{lemma}\label{lem:projection}
Fix $\beta=0.02$ or $0.70$ and a rational $r$. For each $m$ sum
over eligible squarefree divisors $D$ with $e^{\beta T}\le D\le e^T$
for which $r$ is defined and $r-1$ is a unit modulo $D$. Then
\begin{equation}\label{eq:projection}
       \sum_m\sum_D\|\Pi_{m,D}(r)(Kf)_m\|_2^2
                              \le e^{-\beta T/3}\|f\|_2^2 .
\end{equation}
\end{lemma}
\begin{proof}
We pull the projection back through a single digit. Either
the factor $A(x)$ is small or the resulting phase restricts
the digit to a sparse progression.

For a digit $a$ put $g=(a,m)$, $l=m/g$, $D_1=(D,g)$,
$D_2=D/D_1$. Thus $D_2\mid l$ and $(a,D_2)=1$. We claim
\begin{equation}\label{eq:lift}
 \|\Pi_{m,D}(r)(T_a f)_m\|_2^2\le
       \frac{g}{\ph(D_1)^2}
               \|\Pi_{l,D_2}((1-r)/a)f_l\|_2^2 .
\end{equation}
Indeed apply Lemma~\ref{lem:pull} with $q=1$ and $c=-a/g$ in
\eqref{eq:fourier}. The phase on $U_l$ has parameter $(1-r)/a$
and the squared norm of the lift is $\ph(m)/\ph(l)\le g$.

Apply Cauchy--Schwarz over eligible $g$ in each row and over
digits at fixed $g$ as in \eqref{eq:basic}. By \eqref{eq:lift}
the left side of \eqref{eq:projection} is at most
\[
 e^{O(\xi T)}\sum_{l,a}p_a\sum_{g\mid a}
   \sum_{\substack{D_1\mid g\\D_2\mid l}}
       \frac{\|\Pi_{l,D_2}((1-r)/a)f_l\|_2^2}{\ph(D_1)^2},
\]
with the original restrictions. For fixed $a$ there are
$e^{o(T)}$ pairs $g,D_1$, and for fixed $l$ there are
$e^{O(\xi T)}$ choices of $D_2$. If $D_1\ge e^{\beta T/2}$ use
$\ph(D_1)^{-2}\le e^{-\beta T+o(T)}$ and projection norm one.

Otherwise $D_2\ge e^{\beta T/2}$. Bound the multiplicity from
$g,D_1$ and sum over $a$ for fixed $l,D_2$. Since $1-r$ is a
unit, prescribing $s=(1-r)/a$ fixes $a\bmod D_2$. The digits
in this progression have total weight at most
$e^{O(\gamma T)}(1/D_2+1/Y)$. Now \eqref{eq:frame} sums the squared
projections at cost at most $D_2/\ph(D_2)=e^{o(T)}$. These
bounds give at most $e^{-\beta T/2+O(\xi T)}\|f\|_2^2$,
as needed.
\end{proof}

\subsection{Different last digits with large gcds}

Write $Y_a$ for the left endpoint of the bin containing $a$.
On a range of whole bins starting at $A$, with $R$ running over
bin boundaries, define
\begin{equation}\label{eq:ordered}
 (\cK f)_R=\sum_{A\le a<R} w_a(R)T_a f_{Y_a},
       \qquad w_a(R)=\frac{Y_a}{aR}.
\end{equation}
The use of $f_{Y_a}$ forces successive digits to occupy
strictly increasing bins. We retain the same digit tests and
block multipliers. The bin starting at $Y$ has coefficient
$(Y/R)\sum_{a\ {\rm in\ bin}}1/a$, bounded by the bin length
divided by $R$. These coefficients sum to at most one.
Consequently \eqref{eq:basic}, Lemma~\ref{lem:small} and
Lemma~\ref{lem:projection} hold for these ordered operators
at each $R$, using $\|f\|_{\max}=\sup_Y\|f_Y\|_2$ on the right.
Expand over the one or two bins and use the triangle inequality,
also in the direct sum of projection spaces.

\begin{lemma}\label{lem:distinct}
Let $h=\cK^+f$, and let $w_{a,d}$ denote the contribution of
the last digit $a$ to $(\cK^+h)_R$ at conductor $d$, including
its weight. For a second family $f'$ define $w'_{b,d}$ in the same
way, allowing different deletions and bin scalars. Then
\begin{equation}\label{eq:distinct}
  \sum_d\sum_{a\ne b}
         |\langle w_{a,d},w'_{b,d}\rangle|
                \le e^{-cT}\|f\|_{\max}\|f'\|_{\max}
\end{equation}
for some absolute $c>0$.
\end{lemma}
\begin{proof}
Normalize both input norms to one. At fixed $d$ there are at
most $e^{\eta T+O(\xi T)}$ possible last digits on each side, since
$g=(a,d)$ is eligible and $a/g\le2e^{\eta T}$. We have
\begin{equation}\label{eq:pieces}
             \sum_{a,d}\|w_{a,d}\|_2^2\le e^{O(\xi T)} .
\end{equation}
Indeed $\|h\|_{\max}\le e^{O(\xi T)}$, the squared norm of
the restricted digit operator is at most $a$, and
$\sum_{a<R} w_a(R)^2a\le\sum_{a<R}a/R^2=(R-1)/(2R)<1/2$.
The same bound holds after splitting each vector by the preceding
gcd $k\mid d/g$ and summing the squared norms. Use the first bound of
\eqref{eq:basic} on the preceding step, averaging over bins,
then apply $T_a$ separately to the vector at each $k$.

Define $w'_{b,d}[D,r]$ by projecting the vector at the input
conductor $m_b=d/(b,d)$ of the last step by $\Pi_{m_b,D}(r)$
before that step. For a finite set $\mathcal F$ of rational numbers,
using the restrictions on $D$ in Lemma~\ref{lem:projection},
\begin{equation}\label{eq:projected}
 \sum_{b,d}\sum_{r\in\mathcal F}\sum_D
      \|w'_{b,d}[D,r]\|_2^2\le|\mathcal F|e^{-\beta T/3}.
\end{equation}
For fixed $b,D,r$ collect the projections over the input
conductors, putting zero at ineligible conductors. Apply the
squared norm bound $b$ to this vector, sum over $D$ by
\eqref{eq:projection} and use $\sum_{b<R}b/R^2<1/2$.
The same estimates hold on the other side.

\smallskip\noindent\emph{Choosing the projection.}
For distinct last digits write
\[
  g_a=(a,d),\quad g_b=(b,d),\quad j=(g_a,g_b),\quad
  G=g_a/j,\quad H=g_b/j,\quad n=d/j .
\]
After removing the common phase $e(-x/d)$, the two vectors
are lifts from $U_{m_a}$ and $U_{m_b}$, respectively, where
$m_a=n/G$, $m_b=n/H$. We can work on $U_n$ with both vectors.

First suppose $G\ge e^{0.025T}$. Take $D=\operatorname{rad}(G)$,
which is at least $e^{0.02T}$ by \eqref{eq:good}.
The vector for $a$ is constant on the fibers down to $U_{n/D}$.
We may therefore project the vector for $b$ onto functions
constant on these fibers without changing the pairing.
Lemma~\ref{lem:pull} on $U_n$ with $g=H$, $l=m_b$,
$c=-b/g_b$ and $r=q=0$ gives exactly $w'_{b,d}[D,0]$, since
$D_1=(D,H)=1$. If $G<e^{0.025T}\le H$, interchange the two sides.

In the remaining case put $u=a/j$, $v=b/j$. They are distinct
and bounded by $e^{0.026T}$. Split the $a$ vector by its preceding
gcd $k$. Each piece, after removing the last phase, is of the form
\[
                e(ux/n)\,F(x\bmod m_a/k).
\]
In fact substituting $-(a/g_a)x$ into the preceding phase in
\eqref{eq:fourier} gives $e(ax/d)$. We have
$k\ge e^{(0.9-\eta)T}$ by \eqref{eq:split}. From
$\operatorname{rad}(k)$ remove all primes dividing $uv(u-v)$,
and call the result $D$. Then
\[
 D\ge e^{(0.9-\eta)T-0.001T-3(0.026T)}\ge e^{0.70T}.
\]
It is eligible, divides $m_a$ and also divides $m_b$ since
$(D,GH)=1$. The function multiplying $e(ux/n)$ lifts from
$U_{n/D}$. Thus the piece lies in the range of $\Pi_{n,D}(-u)$,
so we may insert this projection on the other side of the
pairing. Lemma~\ref{lem:pull} now gives
$s=(-u)/((-b/g_b)H)=u/v$, replacing the vector for $b$ by
$w'_{b,d}[D,u/v]$. Both $v$ and
$u-v$ are units modulo $D$, as required in
Lemma~\ref{lem:projection}.

\smallskip\noindent\emph{Summing the pairings.}
Use Cauchy--Schwarz over the pairs and pieces.
At fixed $d$ there are at most $e^{2\eta T+O(\xi T)}$ terms,
including the eligible choices of $k$. This also bounds the
multiplicity of any summand of either square sum in
\eqref{eq:pieces} and \eqref{eq:projected}. Hence each case
costs at most
\[
           e^{2\eta T+O(\xi T)}|\mathcal F|^{1/2}e^{-\beta T/6}.
\]
In the first cases $\beta=0.02$ and $\mathcal F=\{0\}$.
In the last $\beta=0.70$ and the number of fractions $u/v$ is
at most $e^{0.052T}$. For sufficiently small $\xi$ the sum is at most $e^{-0.001T}$.
\end{proof}

\section{An ordered average with changing denominators}\label{sec:many}

In the setting of Section~\ref{sec:two} take $T\ge L^{1/25}$
and fix $n\mid N$. Group words by the factor $r\mid n$ removed
from $n$. At position $r$ we have a density $f_r$ admissible
at $n/r$. For a single cutoff and for a family with variable
cutoff $R$, respectively, use the norms
\[
       \|f\|_*=\sum_{r\mid n}\|f_r\|_2,\qquad
       M(F)=\sum_{r\mid n}\sup_R\|F_{r,R}\|_2 .
\]
Each position may have its own maximizing cutoff.

At position $r$ impose \eqref{eq:good} and the additional test
\begin{equation}\label{eq:cap}
              h=(a,n/r)\le H=\exp(\rho T).
\end{equation}
To recover the original gcd in Section~\ref{sec:mobius}, allow
a completely multiplicative weight $\omega$ with $|\omega|=1$
and $\omega(p)=1$ for primes $p\nmid N$. With scalars $|z_Y|\le1$
for the bins, extend \eqref{eq:ordered} to
\begin{equation}\label{eq:family}
 (\cK F)_{r',R}
    =\sum_{\substack{A\le a<R,\ r\mid n\\rh=r'}}^{\rm retained}
           z_{Y_a}\omega(a) w_a(R) T_{a,n/r} F_{r,Y_a}.
\end{equation}
Keep the split \eqref{eq:split} by $g=(a,d)$. Starting with
conductors at most $\exp(T^{50}/2)$, put
\[
                 F_{0,r,R}=(A/R)f_r,\qquad F_j=\cK F_{j-1}.
\]
Each $j$-digit word $u$ in $[A,R)$ with at most one digit
per bin moves $r$ to $r(n/r,P_u)$. For retained words the
weights telescope to $p_{A,R}(u)\omega(P_u)\prod_{a\in u}z_{Y_a}$.

\begin{proposition}\label{prop:ordered}
Let $0\le j\le T^{20}$. Take $\sigma=1$ or, if every $f_r$
has mass zero, $\sigma=3/4$. Uniformly in $\omega$ and the bin scalars,
\begin{equation}\label{eq:run}
                       M(F_j)\le e^{100\xi T}\sigma^j\|f\|_*.
\end{equation}
For input supported at conductor one the prefactor $e^{100\xi T}$
can be replaced by $T^{5.06}$.

Now start at position one with uniform density on a preceding
interval of whole bins ending at $A$, at the same scale and
with the same weight conventions. Let $g$ be its output at
count $j_0$. For the centered input $f_r=g_r-(\E g_r)\one$,
\begin{equation}\label{eq:pair}
                    M(F_j)\le T^{5.59}(3/4)^j
                          \qquad(j_0+j\le T^{20}).
\end{equation}
\end{proposition}

The first comparison in Section~\ref{sec:transfer} uses
\eqref{eq:run}. Later comparisons
have only $O(\log T)$ digits after the junction, so we need
the polynomial bound in \eqref{eq:pair}.

\subsection{Small conductors}

Conductors never decrease. We can therefore treat the low
outputs separately, approximating each bin average by a matrix
on divisors.

\smallskip\noindent\emph{A weighted sieve.}
Suppress the bin scalar. At $n_0=n/r$ fix $h\mid n_0$, $h\le H$.
The probability that a uniform residue has gcd $h$ with $n_0$ is
\[
        u_h(n_0)=\frac1h\frac{\ph(n_0/h)}{n_0/h}.
\]
Fix $d\le e^{T/20}$ coprime to $n_0/h$ and write $d=gm$ with
$(m,n_0)=1$. In the block from $m$ to $d$, write $a=hgk$.
By \eqref{eq:allowed} the conditions on $k$ are just
$(k,n_0/h)=1$ and $(k,m)=1$, since $(g,n_0/h)=(h,m)=1$.
For $v\in U_m$ put
\[
  W(v)=\sum_{\substack{a=hgk\ {\rm in\ bin}\\
         (k,n_0/h)=1,\ k\equiv v\bmod m}} p_a\omega(a)
\]
before imposing the tests \eqref{eq:good}. There is a scalar
$\lambda_{h,d,m}$ of modulus at most one, independent of the bin,
such that
\begin{equation}\label{eq:sieve}
 \sum_{v\in U_m}
  \left|W(v)-\frac{u_h(n_0)}{d}\lambda_{h,d,m}\right|
                       \le \frac{u_h(n_0)}g e^{-T/6000}.
\end{equation}
The scalar may depend on $n_0,\omega$ and equals one for $\omega=1$.

Write $q=n_0/h$, $F(k)=\omega(k)\one_{(k,q)=1}$ and $P=N^K$
for an integer $K\ge e^T$. For $1\le k\le K$,
\[
 F(k)=F((k,P))=\sum_{\substack{t\mid P\\t\mid k}}c(t),
       \qquad c(t)=\sum_{b\mid t}\mu(b)F(t/b).
\]
Indeed $k/(k,P)$ is coprime to $N$. For $\theta'=1/1000$,
using $|c(t)|\le\tau(t)$, we have
\[
 \sum_{t\mid P}\frac{|c(t)|}{t^{1-\theta'}}
 \le \left(\sum_{b\mid P} b^{\theta'-1}\right)^2
 \le \exp\left(8\sum_{p\mid N}p^{\theta'-1}\right)=e^{o(T)} .
\]
Here $p^{\theta'-1}\le3/4$. Sum over all integers up to $L^2$
and at most $L/\log2$ primes above $L^2$ to bound the prime
sum by $O(L^{2\theta'})$.

Only $t$ coprime to $m$ can contribute. For each such $t$
the conditions $t\mid k$, $k\equiv v\bmod m$ give a progression
for $a$ modulo $hdt$. Its normalized harmonic weight is
$1/(hdt)+O(e^{\gamma T}/Y)$ by partial summation.
For $t\le e^{T/4}$ the total error over $v$ is
$O(m e^{\gamma T+T/4+o(T)}/Y)$ after summing over $t$.
For larger $t$ sum over $v$ first. Both actual and main terms
cost at most $O((1+T)e^{\gamma T}/(hgt))$ per $t$ before
multiplication by $|c(t)|$, by counting multiples of $hgt$.
Their total is at most
$(hg)^{-1}\exp((\gamma-\theta'/4)T+o(T))$.
Since $u_h(n_0)\gg1/(hS)$, $h\le H$ and $S\le25\log T$,
these errors suffice for \eqref{eq:sieve}.

The main term is $\omega(hg)/(hd)$ times
\[
   \sum_{\substack{t\mid P\\(t,m)=1}}\frac{c(t)}t
   =\frac1{P'}\sum_{k=1}^{P'} F((k,P')),
\]
where $P'$ is the largest divisor of $P$ coprime to $m$.
Since $q\mid P'$, the summands have modulus $\one_{(k,q)=1}$.
The average thus has modulus at most $\ph(q)/q$ and equals
$\ph(q)/q$ for $\omega=1$.

Since $-(a/g)x=-h kx$ ranges over $U_m$ as $v$ does, the
ideal low-conductor operator at $h$ is $u_h(n_0)$ times
\begin{equation}\label{eq:ideal}
  (P f)_d(x)=\one_{(d,n_0/h)=1}
        \frac{e(-x/d)}d\sum_{m\mid d}\lambda_{h,d,m}
                  \sum_{y\in U_m} f_m(y)\qquad(d\le e^{T/20}).
\end{equation}
On excluded blocks set $\lambda_{h,d,m}=0$. Each block error
has norm at most $u_h(n_0)e^{-T/6000}/\sqrt g$
by \eqref{eq:sieve}, since each permutation followed by a lift
has norm at most $\sqrt g$. On conductors at most $e^{4T}$,
a matrix with block norms at most $B/\sqrt g$ from $d/g$ to $d$
has norm $B e^{o(T)}$, by the row and column calculation at the
end of Lemma~\ref{lem:small}, using $\tau(d)=e^{o(T)}$ here.
The blocks of \eqref{eq:ideal} have norm at most
$\sqrt{\ph(d)\ph(d/g)}/d\le1/\sqrt g$.
Consequently the total sieve error costs at most
$u_h(n_0)e^{-T/6000+o(T)}$ in norm.

For the deleted digits failing \eqref{eq:good}, repeat the
Cauchy--Schwarz calculation in \eqref{eq:basic}, using $\tau(d)$
in the row estimate since these digits may be ineligible.
The squared norm at fixed $h$ is at most
\[
 \exp(\gamma T+O(T/\log T))\sum_{a\ {\rm deleted}} p_a
             \ll \exp(-0.018\xi T)
\]
by \eqref{eq:divisors} for the row and column factors and the
deleted mass bound in Section~\ref{sec:two}. Since
$u_h(n_0)\gg e^{-\rho T}/S$, the actual low step differs from
the ideal step in norm by at most
\begin{equation}\label{eq:error}
                       u_h(n_0)e^{-\xi T/200}.
\end{equation}

\smallskip\noindent\emph{The ideal iteration.}
With $\sigma$ as in Proposition~\ref{prop:ordered}, a product of
$i$ operators \eqref{eq:ideal} has norm at most $e^{o(T)}\sigma^i$. For a single density $f$ the
first step gives coefficients $e(-x/d)q_d$ with
\[
  |q_d|\le \min\{d^{-1/2}\|f\|_2,\ b(f)\},\qquad
                  b(f)=\max_{m,y}|f_m(y)|,
\]
by $\sum_{m\mid d}\ph(m)=d$. Subsequent steps give
\[
         q'_d=\frac1d\sum_{m\mid d}\lambda_{h,d,m}\mu(m)q_m
\]
or zero, since $\sum_{y\in U_m}e(-y/m)=\mu(m)$ by inclusion-exclusion.
Thus after two steps $|q_d|\le\tau(d)b(f)/d$.
For $d>1$,
\[
         \sum_{m\mid d}|\mu(m)|\frac{\tau(m)^2}{m}
             =\prod_{p\mid d}(1+4/p)\le \tfrac34\tau(d)^2 .
\]
Indeed each local ratio is at most $3/4$. At conductor one
the modulus cannot increase and vanishes for centered input.
Induction gives, for $i\ge2$,
\begin{equation}\label{eq:envelope}
            |q_d|\le 2\sigma^i\,\frac{\tau(d)^2}{d}b(f).
\end{equation}
We use the sharper majorant
\[
   B(d)=\prod_{p\mid d}(1+4/\sqrt p),\qquad
   |q_d|\le 3\sigma^i\,\frac{B(d)}d
     \begin{cases}\|f\|_2 & i=2,\\ b(f)& i\ge3.\end{cases}
\]
For $i=2$ use $\sum_{m\mid d}|\mu(m)|m^{-1/2}\le B(d)$
on the first-step bound. For $i\ge3$ use \eqref{eq:envelope}
at $i-1$ and the product above. This refinement gives $B(p)\to1$.
The norm bound follows from \eqref{eq:divisors} for $i\ge2$
and the block estimate for $i=1$.

Fix the occupied bins and the $h$'s and divide out the $u_h$'s.
Both the actual and ideal steps preserve zero mass. Expanding
the difference of the two products by the locations of the
errors \eqref{eq:error} gives a norm bound, for $i\le T^{20}$, of
\[
 \sum_{j=1}^i\binom ij e^{-j\xi T/200+(j+1)o(T)}
                       \sigma^{i-j}
                 \le e^{-\xi T/400}\sigma^i .
\]
\smallskip\noindent\emph{Summing over removed factors.}
For $i\ge2$ assign initial weights $\|f_r\|_2$ if $i=2$ and
$b(f_r)$ if $i\ge3$. Propagate them for $i$ steps from $r$ to
$rh$ with multipliers $u_h(n/r)$, $h\le H$. The resulting
weights $v_r$ are independent of the bins and $R$, with
\[
       \sum_r v_r\le B_i(f)=
       \begin{cases}\|f\|_* & i=2,\\
                    \sum_r b(f_r)&i\ge3.\end{cases}
\]
For each $R$ the probabilities of the bin choices sum to at
most one by \eqref{eq:law}. Thus the low coefficients of
$F_{i,r,R}$ are bounded by $3\sigma^i B(d)v_r/d$ up to an
error of $M$-norm at most $e^{-\xi T/400}\sigma^i\|f\|_*$,
using initial weights $\|f_r\|_2$ for the errors throughout.

\smallskip\noindent\emph{Leaving the low conductors.}
One or two further applications of either part of $\cK$, now
allowing high outputs, give $M$-norm at most
\begin{equation}\label{eq:low-end}
       \sigma^i\left(T^{9/2+o(1)} B_i(f)+e^{-\xi T/500}\|f\|_*\right).
\end{equation}
Indeed \eqref{eq:allowed} gives $hg\mid a$, so the weights
$w_a(R)\le1/R$ at fixed $h,g$ sum to at most $1/(hg)$.
Multiplying the bound at $d/g$ by $1/(hg)$ gives
$3\sigma^i B(d/g)v_r/(hd)$. Each step thus replaces $B$
by $d\mapsto\sum_{g\mid d}B(d/g)$ and sends $v_r$ to $rh$
with factor $1/h$ at total cost $\sum_{h\mid N}1/h\ll S$. After $k\le2$ steps the resulting
function has value $1+k+O(p^{-1/2})$ at $p$ and polynomial
growth in $e$ at $p^e$. Summing squares over at most $d$ units
for each $d\le e^{4T}$ gives the asserted norm by the refinement
of \eqref{eq:divisors}, since $(1+k)^2\le9$ and $S\le25\log T$.
To handle the error, first fix the
last one or two bins. At fixed $h$ the bin blocks have norms
$O(e^{\gamma T}/\sqrt g)$ by counting multiples. The block
matrix bound and summing over $h\le H$ cost at most
$e^{2\rho T}$ per step, absorbed by $e^{-\xi T/400}$.
The bin weights in \eqref{eq:ordered} sum to at most one.
These estimates apply to the supremum in $R$ for each fixed
input position and list of subsequent $h$'s.

\subsection{The contribution of equal digits}\label{sec:ending}

For $i\le3$ steps we can fix the incoming position $r$ and
the $i$ factors $h$. Then \eqref{eq:allowed} only deletes digits
from each block, so Section~\ref{sec:two} applies at a cost of
at most $H^i$ per $r$. For longer runs we sum over the removed
factors once for each common ending.

For real coefficients $c(r)$ put, with $h=(a,n/r)$,
\[
 D_R(U;c)^2=
 \sum_{A\le a<R} w_a(R)^2
  \left\|\sum_{r\mid n:\,h\le H}
                c(rh) T_{a,n/r} U_{r,Y_a}\right\|_2^2 .
\]
We omit \eqref{eq:good} here since it depends only on $a$,
so dropping it adds nonnegative terms. For $Z$ uniform modulo
$n$, Lemma~\ref{lem:overlap} gives
\begin{equation}\label{eq:diagonal}
 D_R(U;c)^2=
 \sum_{A\le a<R} w_a(R)^2 a\,
  \E_Z\left\|\sum_{r\mid n:\,h\le H}
          c(rh)\one_{h\mid Z} U_{r,Y_a}\right\|_2^2 .
\end{equation}
For errors we also use
\begin{equation}\label{eq:diag-error}
 D_R(U;c)\le
    \sum_{\substack{r,h:\ rh\mid n\\h\le H}}
          |c(rh)|\frac1h\sup_Y\|U_{r,Y}\|_2 ,
\end{equation}
by the triangle inequality over $r,h$ and
$\sum_{a<R,\,h\mid a}w_a(R)^2a/h\le1/h^2$.

\smallskip\noindent\emph{One step.}
Write $M_j=M(F_j)$ and $\epsilon=\xi/1000$. For $j\ge4$
we claim that some $v_{j,r}\ge0$ independent of $R,c$ satisfy
\begin{align}
 \left\|\sum_r c(r)F_{j,r,R}\right\|_2
   &\le D_R(F_{j-1};c)+\sum_r |c(r)|v_{j,r},\label{eq:rec}\\
 \sum_r v_{j,r}
   &\le e^{-\epsilon T}(M_{j-2}+M_{j-3}+\sigma^j M_0)
                   +T^{9/2+o(1)}\sigma^{j-3}B_{j-2}(f).\label{eq:v}
\end{align}
Expand the squared norm for $\cK^+\cK^+V$. At fixed last
digit $a$ the $+$ restriction is a common orthogonal projection
on output conductors, depending only on $a,d,Y_a$. The scalar
$z_{Y_a}\omega(a)$ is also common. Thus equal last digits
contribute at most $D_R(\cK^+V;c)^2$. For distinct last digits
fix the input position and both removed factors on each side.
Apply Lemma~\ref{lem:distinct}, sum and take square roots to get
\begin{align}
 \left\|\sum_{r'}c(r')(\cK^+\cK^+V)_{r',R}\right\|_2
 &\le D_R(\cK^+V;c)\notag\\
 &\quad+ e^{-c_1 T}
       \sum_{\substack{r,h_1,h_2:\ rh_1h_2\mid n\\h_1,h_2\le H}}
       |c(rh_1h_2)|\sup_Y\|V_{r,Y}\|_2 \label{eq:plus}
\end{align}
for an absolute $c_1>0$.

Take $V=F_{j-2}$ and put $E_i=\cK^-F_{i-1}$. To recover $F_j$
add $E_j+\cK^+E_{j-1}$. Replacing $\cK^+V$ by $F_{j-1}$ inside
$D_R$ costs at most $D_R(E_{j-1};c)$. Thus \eqref{eq:diag-error}
and \eqref{eq:plus} give \eqref{eq:rec} with
\[
 \begin{aligned}
 v_{j,s}={}&\|(E_j+\cK^+E_{j-1})_s\|_{\max}
       +\sum_{\substack{rh=s\\h\le H}}\frac{\|(E_{j-1})_r\|_{\max}}h\\
 &+e^{-c_1T}\sum_{\substack{rh_1h_2=s\\h_1,h_2\le H}}\|V_r\|_{\max}.
 \end{aligned}
\]
Each maximum runs over all cutoffs, so $v_{j,s}$ is independent
of $R,c$. Summing over $s$ introduces a factor at most
$\sum_{h\mid N}1/h\ll S$ in the second term and $H^2$ in the third.

For $i=j,j-1$ split $E_i$ by input conductor.
The high part $\cK^-P_{\rm hi}\cK F_{i-2}$ has $M$-norm at
most $H^2 e^{-cT}M_{i-2}$ by Lemma~\ref{lem:small}. A further
$\cK^+$ costs $e^{O(\xi T)}$ by \eqref{eq:basic}. For the low
part use \eqref{eq:low-end} with $i-1\ge2$, including the extra
step if needed. This gives \eqref{eq:v} since $M_0=\|f\|_*$,
$B_{j-1}(f)\le B_{j-2}(f)$, $S\le25\log T$ and $\xi$ is
sufficiently small.

\smallskip\noindent\emph{A whole common ending.}
Set $v_{3,r}=\sup_R\|F_{3,r,R}\|_2$. Let $C$ be the largest
right endpoint and put
\[
            H_C=1+\sum_{1\le a<C}1/a,
            \qquad U_r=\sum_{t\mid n/r}1/t .
\]
For $j\ge3$ we will prove
\begin{equation}\label{eq:whole}
  M_j\le\sum_{k=0}^{j-3}\sum_{r\mid n}
               v_{j-k,r}\sqrt{U_r}\,\sqrt{2H_C\,2^{-k}} .
\end{equation}
Here $U_r\le N/\ph(N)\ll S$ by the Euler product, and
$H_C\le 2+T$.

Consider endings $u=(a_1,\ldots,a_k)$
in distinct increasing bins below $R$. Write
\[
  B_R(u)=\prod_{\nu=1}^k w_{a_\nu}(R_\nu)^2a_\nu,\qquad
        R_k=R,\qquad R_\nu=Y_{a_{\nu+1}}\quad(\nu<k).
\]
Use $B_R(\varnothing)=1$. At entering position $r$ let
$t_r(u)=(n/r,P_u)$ and define
\[
   A_{k,R}(r;c)^2=\sum_{u:\,|u|=k}
       B_R(u)\,\frac{|c(r t_r(u))|^2}{t_r(u)},
\]
summing over endings subject only to \eqref{eq:cap} from $r$
and taking the nonnegative square root. In particular $A_{0,R}(r;c)=|c(r)|$.
For digit $a$ and uniform residue $Z$ let
\[
  c_{a,Z}(s)=c(sh)\one_{h\mid Z},\qquad h=(a,n/s),
\]
with value zero if $h>H$. Separating the
last digit gives
\[
 A_{k+1,R}(r;c)^2=\sum_{A\le a<R}w_a(R)^2 a\,
            \E_Z A_{k,Y_a}(r;c_{a,Z})^2 .
\]
Indeed, appending $a$ to $u$ multiplies $t_r(u)$ by
$h=(a,n/(r t_r(u)))$, and the test $h\mid Z$ has probability
$1/h$. Thus \eqref{eq:rec} and \eqref{eq:diagonal} give
\[
   \left\|\sum_s c(s)F_{j,s,R}\right\|_2
       \le\sum_{k=0}^{j-3}\sum_r v_{j-k,r} A_{k,R}(r;c).
\]
Induct on $j$, using the triangle inequality in the weighted
$L^2$ space of $(a,Z)$ at each step.

\smallskip\noindent\emph{Summing over outputs.}
For each $G$ take $c(s)=\one_{s=G}$ and a maximizing cutoff
$R_G$. At fixed $r,k$ only $G=rt$ with $t\mid n/r$ contribute.
The coefficients of $v_{j-k,r}$ sum to at most
\[
    \sqrt{U_r}\left(\sum_{t\mid n/r}
             \sum_{\substack{|u|=k\\t_r(u)=t}} B_{R_{rt}}(u)
                  \right)^{1/2}
\]
by Cauchy--Schwarz. A weight is zero if the ending lies outside
the indicated range. For any fixed cutoff the total weight of
$k$-digit endings is at most $2^{-k}$, by iteration of
$\sum_{a<R}w_a(R)^2a\le\sum_{a<R}a/R^2\le1/2$.
For $k\ge1$ replace just the last factor $w_a(R_{rt})^2 a$ by
$1/a$. The remaining factors are independent of $R_{rt}$.
Each ending specifies a unique $t$, so the double sum is now
bounded by $H_C 2^{-(k-1)}$. For $k=0$ it is one. This proves
\eqref{eq:whole}.

\begin{proof}[Proof of Proposition~\ref{prop:ordered}]
By \eqref{eq:basic}, $M_i\le e^{93\xi T}\|f\|_*$ for $i\le3$,
allowing the $H^i$ choices. Substitute \eqref{eq:v} into
\eqref{eq:whole} and divide by $\sigma^j$. The resulting
geometric series has ratio $1/(\sqrt2\,\sigma)<1$. Hence
\[
 \max_{i\le j}\frac{M_i}{\sigma^i}\le
     T^{1/2+o(1)}\max_{i\le3}M_i+T^{5+o(1)}\|f\|_*
                 +o(1)\max_{i\le j}\frac{M_i}{\sigma^i} .
\]
Absorbing the last term proves \eqref{eq:run}.
For input at conductor one the initial
four norms are at most $T^{9/2+o(1)}\|f\|_*$ by the $1/(hg)$
argument of \eqref{eq:low-end}. Starting with the indicator of
$d=1$ gives a majorant with value $i$ at $p$ after $i\le3$
steps, to which we apply the same divisor estimate up to $e^{3T}$.
Thus $T^{5+o(1)}$ suffices, and in particular $T^{5.06}$.

\smallskip\noindent\emph{Restart after centering.}
For \eqref{eq:pair} we have $\sum_r b(f_r)\le1$. Centering
sets the coefficient at conductor one to zero. Each other
coefficient is bounded by the sum of the original word
probabilities reaching $r$.

For $0\le i\le\min(4,j)$ we have $j_0+i\le T^{20}$.
To bound $M_i$, first propagate $g$.
By positivity in residue space we can drop the scalars and
$\omega$ and sum over all splits of $j_0+i$ between the intervals.
The resulting majorant is the positive average on the joined
interval from uniform residues, of $M$-norm at most $T^{5.06}$.
The subtracted family starts at conductor one with total norm
at most one, giving the same bound. Thus $M_i\le2T^{5.06}$.
For $j\le4$ this proves \eqref{eq:pair}, since
$2T^{5.06}\le T^{5.59}(3/4)^4$ for large $T$.
For $j\ge5$ start \eqref{eq:whole} at stage four with
$v_{4,r}=\sup_R\|F_{4,r,R}\|_2$. Now $B_{i-2}(f)\le1$
in \eqref{eq:v} for $5\le i\le j$. The same maximum estimate
therefore costs at most $T^{5.56+o(1)}$, proving \eqref{eq:pair}.
\end{proof}

\section{Counting predecessors for the initial digits}\label{sec:reverse}

Many initial digits lie below the scales of Proposition~\ref{prop:ordered}.
We control them by counting backwards from each output numerator.

\begin{lemma}\label{lem:reverse}
Start with uniform residues and any positive denominator $n$.
Under \eqref{eq:law} on $[1,R)$ retain any subset of the
$j$-digit words with $\prod_{a\in u}\tau(a)\le V_0$, $V_0\ge1$.
Allow each probability a multiplier of modulus at most one.
For the weighted output densities $f_H$ at removed factor $H$,
\begin{equation}\label{eq:reverse}
       \sum_H\|f_H\|_2
          \le \sqrt{V_0}\,\big(C_1(1+\log R)^3\big)^j
\end{equation}
for an absolute $C_1$.
\end{lemma}
\begin{proof}
By positivity we may omit the multipliers. Suppose $j\ge1$.
For each word put
$n_0=n$ and $h_i=(a_i,n_{i-1})$, $b_i=a_i/h_i$,
$n_i=n_{i-1}/h_i$. With $z_0$ uniform on the residues, use
the numerator coordinates
\[
                    z_i=n_i-b_i z_{i-1}.
\]
At fixed $H=\prod h_i$, this change from normalized residues
preserves all inner products. Indeed the final classes have
modulus $B_u=P_u/H$ coprime to $n_j=n/H$, so multiplying their
phases by $n_j$ leaves the compatibility tests unchanged.
With $z=z_j$ each word contributes
\[
                 c_u(z)=\frac1{RH}\one_{z\equiv n_j C_u\bmod B_u}
\]
to the density in these coordinates. This is the push of uniform
residues with weight $1/(RP_u)$.

\smallskip\noindent\emph{Ranking the predecessors.}
First sum over words with a fixed list $\mathbf h=(h_1,\ldots,h_j)$,
so the $n_i$ are known. Starting at an integer representative
of $z$, consider at step $i$ all $b$ with
\[
       1\le b\le R,\qquad (b,n_i)=1,\qquad b\mid n_i-z_i.
\]
Each gives at most one digit $h_i b$ and one predecessor
$(n_i-z_i)/b$. Rank the candidates in increasing order.
With $U=1+\log R$, the sum of reciprocal ranks is at most $U$.

On a contributing path the rank of $b_i$ is at most $\tau(a_i)F_i$,
where
\[
       F_i=\sum_{\substack{d\le a_i\\(d,n_i)=1}}\one_{d\mid z_{i-1}}.
\]
Indeed each candidate $b\le b_i$ divides $b_i z_{i-1}$.
The pair $(c,d)=((b,b_i),b/(b,b_i))$ determines $b$, with
$c\mid a_i$ and $d$ counted by $F_i$. Iterating the reciprocal
rank bound over the reverse choices gives
\[
       \sum_{u:\,c_u(z)>0}\frac1{\prod_i\tau(a_i) F_i}\le U^j.
\]
For the density $f_{\mathbf h}$ restricted to this list,
Cauchy--Schwarz now gives
\[
  |f_{\mathbf h}(z)|^2\le
       \frac{V_0 U^j}{(RH)^2}
       \sum_{u:\,c_u(z)>0}\prod_i F_i .
\]
Average $z$ over a common multiple of all $dP_u/H$ with $d\le R$.
Each class has proportion $H/P_u$. Within it $z_0$ runs through
complete periods for all the tests in the $F_i$ simultaneously,
since the map from $z_0$ to $z$ has slope $\pm P_u/H$.
Since $\sum_{\mathbf h}1/H\le U^j$, a second Cauchy--Schwarz gives
\[
 \left(\sum_H\|f_H\|_2\right)^2
 \le U^j\sum_{\mathbf h}H\|f_{\mathbf h}\|_2^2
 \le\frac{V_0 U^{2j}}{R^2}
       \sum_{u:\, |u|=j}\frac1{P_u}\,
                         \E_{z_0}\prod_i F_i .
\]
We have dropped all extra deletions in the last sum.

\smallskip\noindent\emph{Recovering divisors at the input.}
In expanding $\prod_i F_i$ let $d_i$ denote the chosen divisors and put
\[
         g_1=d_1,\qquad g_i=(d_i,z_{i-2})\quad(i\ge2).
\]
For $i\ge2$, $g_i\mid n_{i-1}$ by the recurrence for $z_{i-1}$.
All earlier $b$'s are units at its prime factors. Running the
recurrence backwards shows $g_i\mid z_0$, also true for $i=1$.
The $g_i$ are pairwise coprime since $g_k\mid n_{k-1}\mid n_i$
for $k>i$, whereas $(g_i,n_i)=1$.

\smallskip\noindent\emph{Summing the digits.}
Fix $z_0$ and the $g_i$. Suppose we have reached digit $i$
with $d_i$ specified. Set $a_0=0$ and $A=\max(a_{i-1}+1,d_i)$.
We claim that the sum over the remaining digits and auxiliary
divisors, with weight $1/(a_i\cdots a_j)$, is at most
\[
                       \frac{R}{A}(2U^2)^{j-i}.
\]
For $i=j$ this follows by bounding each summand by $1/A$.
For $i<j$ write $g=g_{i+1}$ and $d_{i+1}=ge$. Multiplying
$d_{i+1}\mid z_i$ by $h_i$ and cancelling $g$ gives
\[
       a_i(z_{i-1}/g)\equiv n_{i-1}/g\pmod e .
\]
The coefficient is a unit by the choice of $g$. Thus for
fixed $e$ the original digit $a_i$ lies in one progression,
even though its gcd has not been fixed. Its reciprocal sum is
at most $1/A+U/e$, by separating the first term. The next
threshold is at least $\max(a_i,e)$. The induction therefore
follows from
\[
  \sum_{e\le R}\sum_{\substack{A\le a<R\\a\text{ in the progression}}}
           \frac1{a\max(a,e)}
   \le \sum_{e\le R}\frac{1/A+U/e}{\max(A,e)}
   \le \frac{2U^2}{A}.
\]
At $i=1$ the first divisor is $g_1$. Averaging over $z_0$
costs a factor $1/\prod_i g_i$ by the input tests. Summing over
the $g_i\le R$ costs at most $U^j$, giving
$V_0(2U^5)^j/R$ as a bound for the square of the sum of norms.
This proves \eqref{eq:reverse} with $C_1=2$. The empty word
satisfies the bound directly.
\end{proof}

\section{Transfer to the rational grid}\label{sec:transfer}

Fix $M\mid N$ with $M\ge e^{0.99L}$. On the grid of denominator
$M$ and under $\Pr_*$, record $(\mathbf J_D(X),G_M)$ with
$G_M=(M,P_u)$ for the word below $X$. Give each word the
additional weight $\omega(P_u)$ of Section~\ref{sec:many}.
We first prove that the sum of absolute differences between
these weighted measures is $O(e^{-cL/x})$, uniformly in
$M,\omega$ and $x=\log X$ in the range of
Theorem~\ref{thm:comparison}. The same bound holds for the
probability of termination below $X$ on this grid. In
Section~\ref{sec:mobius} we use the weights to recover $(N,P_u)$
and sum over $M$. Here $c$ denotes a positive absolute constant
that may change from line to line.

\subsection{Keeping the denominator large}

Put $g_a=(N,a)$. For $0\le z\le1/3$ and $U\ge1$ set
\[
 F(z)=\sum_{a\le U}\frac{g_a^z}a,\qquad
 K(z)=\sum_{d\mid N}\Lambda(d)d^{z-1},
\]
where $\Lambda$ is the von Mangoldt function. If $0\le s\le z$,
\begin{equation}\label{eq:budget}
 F(z)-F(s)\le(z-s)\sum_{a\le U}\frac{g_a^z\log g_a}a
                      \le(z-s)K(z)F(z).
\end{equation}
Indeed, expand $\log g_a=\sum_{d\mid g_a}\Lambda(d)$, write
$a=db$ and use $g_{db}\le d g_b$.
For $V\ge1$ we have $\sum_{d\le V}\Lambda(d)/d\le 2\log V$
by summing $\log a$ up to $V$ and using
$\lfloor V/d\rfloor\ge V/(2d)$. Thus
$\sum_{d\mid N}\Lambda(d)/d\le 2S+1$ by splitting at $L$,
since $\sum_{d\mid N}\Lambda(d)=L$. Splitting $K(z)$ at
$L^{3/2}$ now gives $K(z)\le e^{3zS/2}(2S+1)+1$.

\smallskip\noindent\emph{Cumulative loss.}
Take $\theta=1/(6S)$. Since $e^{1/4}\le4/3$, we have
$K(\theta)\le3S$ for large $N$. By \eqref{eq:budget},
$F(\theta)-F(0)\le F(0)$. Using $G(X)\le\prod_{a\in u}g_a$
and independence, with $U=X$ we obtain
\[
 \E_*G(X)^\theta\le
 \prod_{a<X}\left(1+\frac{g_a^\theta-1}{a+1}\right)
 \le e^{F(\theta)-F(0)}\le e^{1+x}.
\]
As $x\le L/(96 S)$, Markov's inequality gives
\begin{equation}\label{eq:budget-tail}
                  \Pr_*(G(X)>e^{0.09L})\le e^{-L/(1000S)} .
\end{equation}
Since $G_M\le G(X)$, outside this event the denominator
$M/G_M$ stays at least $e^{0.90L}$ throughout.

\smallskip\noindent\emph{Exceptional bins.}
For $\theta'=1/1000$ and $U=e^T$, divide $[0,\theta']$ into
$\lceil 2\theta' K(\theta')\rceil+1$ equal parts. On each,
\eqref{eq:budget} allows at most a doubling of $F$, since
$K$ is increasing. Thus
$F(\theta')\le(1+T)\exp(O(L^{0.002}))$.
Since $T\ge L^{1/25}$, the harmonic cost of $g_a>e^{\rho T}$
is $O(e^{-\theta'\rho T/2})$. This covers all possible failures
of \eqref{eq:cap} as $h\mid g_a$.

Call a bin \emph{exceptional} if it contains multiple selections
or a digit failing \eqref{eq:good} or \eqref{eq:cap}. For probability
bounds replace failure of \eqref{eq:cap} by $g_a>e^{\rho T}$.
These larger events are independent across disjoint bins.
Writing $J_I$ for the count in bin $I$, we have at each scale
\begin{equation}\label{eq:exception}
 \sum_I \E_*\left[\one_{I\ {\rm exceptional}}
                           e^{\nu_0 T J_I}\right]\ll e^{-cT}
\end{equation}
even for the larger events. Take $\nu_0>0$ sufficiently small
compared with $\xi,\gamma,\theta'\rho$. The single selections
are covered by the preceding bound and Section~\ref{sec:two}.
For a bin of expected count $\mu_I\ll e^{-\gamma T}$, the
contribution of multiple selections is at most
$\sum_{j\ge2}(\mu_I e^{\nu_0 T})^j/j!\ll\mu_I^2 e^{2\nu_0 T}$.
Sum using $\sum_I\mu_I\ll1+T$.

\subsection{Cells and comparison intervals}

Each residue comparison uses whole cells $[D^i,D^{i+1})$.
Within a cell at scale $T$, round the bin lengths $Y e^{-\gamma T}$
up to integers and merge any short final fragment with the
preceding bin.

\smallskip\noindent\emph{Extracting cell counts.}
On $[A,C)$ with $q$ cells give every bin of cell $i$ the scalar
$e(v_i)$. Extract counts $(j_i)$ by multiplying by
$e(-\sum_i v_i j_i)$ and averaging each $v_i$ over the multiples
of $1/(C+1)$ in $[0,1)$. This is exact since all counts are at
most $C$. Each vector fixes the total count on either side of
a cell boundary. By linearity of centering and propagation,
\eqref{eq:pair} therefore holds for each vector.
For logarithmic width $v=q\log D$ the number of vectors with
total count at most $1.30v$ is bounded for any $b>0$ by
\[
           e^{1.30bv}\sum_{j_1,\ldots,j_q\ge0}
                      e^{-b\sum_i j_i}
                  =e^{1.30bv}(1-e^{-b})^{-q}.
\]
Take $b=10^{-5}$, $\delta=10^{-4}$ and $D$ so large that
this is at most $e^{\delta v/2}$.

\smallskip\noindent\emph{Small cutoffs.}
If $17x^2\le L$, compare words directly using \eqref{eq:grid}.
Keep counts at most $J_0=\lfloor(\log M)/(2x)\rfloor$.
Since $\E_*J(X)\le x$, the exponential moment at $\log 2$ gives
$\Pr_*(J(X)>J_0)\le e^x 2^{-J_0}\ll e^{-cL/x}$.
On $0<m<M$ each retained word has open grid mass
within $1/M$ of \eqref{eq:law}, hence relative error at most
$XP_u/M\le X/\sqrt M\le e^{-0.48L}$ for large $N$.
Subtracting the retained masses from one bounds the omitted
grid mass by $O(e^{-cL/x})$. These estimates survive weighting
by $\omega(P_u)$ and give both assertions in this range.

\smallskip\noindent\emph{Overlapping intervals.}
Suppose henceforth $17x^2>L$. Put
\[
 r=\left\lceil\frac{0.005\sqrt L}{\log D}\right\rceil,\quad
 R_0=D^{19r},\quad R_1=D^{20r},\quad t=\log R_1,\quad
 W=\left\lceil\frac{32S+L/(1000x)}{\log D}\right\rceil\log D .
\]
Then $0.1\sqrt L\le t\le0.102\sqrt L$ and $x>2t$ for large $N$.
Also $32S+L/(1000x)\le W$ and $W+\log D\le0.0051\sqrt L$.

Use the experiments of Section~\ref{sec:junction}, first with
$(A,Y,C)=(1,R_0,R_1)$. Then move the junction one cell at a
time. For successive powers $Y$ of $D$ with $R_0<Y\le Xe^{-W}$
take $A=Y/D$ and $C=Ye^W$. Compare the segment $[Y_*,X)$
after the last junction $Y_*$ directly with $\Pr_*$. Its
logarithmic width lies in $[W,W+\log D)$.

For each triple put $w=\log(C/Y)$ and $v=\log(C/A)$. Require
at least $0.75w$ digits on $[Y,C)$ and at most $1.30v$ on
$[A,C)$. The number of count vectors is then at most $e^{\delta t}$
in the first comparison and $e^{\delta w}$ thereafter, since
$v=W+\log D\le2w$ in the later triples. Impose the same upper
count bound on the final segment, with $v=\log(X/Y_*)$.

Under $\Pr_*$ these restrictions cost $O(e^{-0.033W}+e^{-ct})$
per comparison. Indeed an interval of logarithmic width $z$
has mean count $z+O(1)$. Using the exponential moment at
$\log\alpha$ as in the proof of Theorem~\ref{thm:main} bounds
the respective tails by $O(e^{-(\alpha\log\alpha-\alpha+1)z})$.
The rate exceeds $0.034$ for both $\alpha=0.75$ and $1.30$.

\subsection{Comparisons in residue space}

Start with uniform residues. At each junction $Y$, for every
count record and removed factor, subtract the uniform density
of the same mass and propagate the difference to $C$.
The weights $\omega(P_u)$ multiply over adjacent intervals.
Estimate all discarded probabilities under $\Pr_*$.

\smallskip\noindent\emph{The first comparison.}
Start at denominator $M$. On $[R_0,R_1)$ discard paths with
any exceptional bin at scale $t$, at cost $O(e^{-ct})$ by
\eqref{eq:exception}. Below $R_0$ the scales are smaller, so
discarding every exceptional bin would cost too much. Instead
we bound their combined effect on the input norm at $R_0$.

Work downwards from $R_0$. If the upper logarithmic endpoint is
$s\ge t^{1/10}$, take lower endpoint
$D^{\lfloor0.92s/\log D\rfloor}$ and use scale $s$.
This gives $O(\log t)$ ranges with sum of scales $O(t)$.
Stop on reaching an endpoint $R_*$ with $\log R_*<t^{1/10}$.
In particular each scale used is at least $L^{1/25}$ for large $N$.

For the word $u_*$ below $R_*$ put $b=2(1+\log R_*)^3$.
Retain prefixes with $Z\le10^{-6}t$, where
\[
       Z=\log\Big(b^{|u_*|}\prod_{a\in u_*}\tau(a)\Big)
                  +\sum_{I\ {\rm exceptional}}s(I)J_I ,
\]
and $s(I)$ is the scale of bin $I$ between $R_*$ and $R_0$.
By independence the expression inside the logarithm has expectation
at most
\[
 \exp\Big(b\sum_{a<R_*}\tau(a)/a\Big)
       \le \exp\big(2(1+\log R_*)^5\big)=e^{o(t)} ,
\]
where the inequality follows by writing $a=de$.
For the second term enlarge the exceptional events as in
\eqref{eq:exception}. Its exponential moment at $\nu_0\le1$
is bounded by $\exp(\sum_s O(e^{-cs}))=O(1)$.
Thus $\Pr_*(Z>10^{-6}t)\ll e^{-ct}$ by Markov's inequality.

Fix the cell scalars. On any consecutive bins at scale $s$
prescribe the total count $j$ and the number $k$ of digits
in exceptional bins. We claim that the operator norm for
$\|\cdot\|_*$ is at most $e^{100\xi s+sk}$. The count and
conductor hypotheses hold since $j\le1.30t$, accumulated
products are at most $e^{1.30t^2}$ and $s\ge t^{1/10}$.

For $k=0$ use \eqref{eq:run} with $\sigma=1$. Otherwise split
at the first exceptional bin $I$, fixing the count before it
and the count $l\ge1$ in it. The preceding run costs at most
$e^{100\xi s}$. Each word in $I$ restricts the entering positions
to those making $I$ exceptional, then costs at most $e^{sl/2}$
times its probability by Lemma~\ref{lem:overlap}. Nonempty
words have total probability at most $\sum_{a\in I}1/a$.
By induction on $k$ the remaining run costs at most
$e^{100\xi s+s(k-l)}$. Dividing by the claimed bound gives
\[
         (j+1)^2 e^{100\xi s-s/2}\sum_I\sum_{a\in I}1/a
             \le (j+1)^2 e^{100\xi s-s/2}(1+s)\le1 .
\]

At each range endpoint $Y\le R_0$, retain only prefixes whose
contribution to $Z$ below $Y$ is at most $E$. For each fixed count
up to $1.30t$ we claim that the sum of output norms is at most
$e^{E+10^{-9}\log Y}$.

At $R_*$ each retained word of length $j$ satisfies
$1\le\prod_{a\in u_*}\tau(a)\le e^E/b^j$. Thus $b^j\le e^E$,
and Lemma~\ref{lem:reverse} with $V_0=e^E/b^j$ and $C_1=2$ gives
\[
              \sqrt{V_0}\,b^j=e^{E/2}b^{j/2}\le e^E .
\]
To append a range with $s=\log Y$, fix $j,k$ and apply induction
at the previous endpoint, whose logarithm is at most $0.92s$.
The remaining budget $E-sk$ cancels the factor $e^{sk}$.
For sufficiently small $\xi$ and large $t$ the remaining cost
is $(1+1.30t)^2 e^{100\xi s}\le e^{0.08\cdot10^{-9}s}$,
closing the induction.

Take $E=10^{-6}t$ at $R_0$ and center, costing at most a
factor two. Use \eqref{eq:run} with $\sigma=3/4$ on $[R_0,R_1)$,
whose count is at least $0.02t$. Each count vector specifies
its total count. After extracting and summing over the vectors,
the sum of norms of the differences at $R_1$ is at most
\begin{equation}\label{eq:first}
  2e^{(\delta+10^{-6}+10^{-9}+100\xi)t}(3/4)^{0.02t}
                                       \le e^{-0.001t}.
\end{equation}

\smallskip\noindent\emph{Later comparisons.}
Start at any $n\mid N$. Use scale $T=\log C$ on both
intervals, which lie in $[e^{0.9T},e^T]$ since
$W+\log D\le0.0051\sqrt L$ and $T\ge0.09\sqrt L$.
Discard paths with an exceptional bin at cost $O(e^{-cT})$ by
\eqref{eq:exception}. By \eqref{eq:pair}, after extracting
and summing over the count vectors the bound is
\begin{equation}\label{eq:next}
     T^{5.59} e^{\delta w} (3/4)^{0.75 w}
                                      \le e^{-0.033 W}.
\end{equation}
We used $T\le L$, $w\ge W\ge32 S$ and
$0.75\log(4/3)-\delta-5.59/32>0.033$. Both \eqref{eq:first} and
\eqref{eq:next} sum the $L^2$ norms over count records and
the \emph{total} removed factor. We lift the restrictions
within each comparison, so they may vary between comparisons.

\subsection{Numerator counts on the grid}

In the two experiments of Section~\ref{sec:junction} assume
$n\mid N$ and $\log n\ge0.90L$ at entry. On starting the
algorithm at $A'$ with denominator $n_0$, give each integer
$0<m<n_0/A'$ mass $A'/n_0$. Thus $(A',n_0)=(A,n)$ in the
first experiment and $(Y,n/r)$ in the second, where the
independent prefix removes $r$. Keep only open outputs at $C$.
Record the cell counts, total removed factor $G$ and final
numerator. Each experiment has mass at most one before weighting.

\smallskip\noindent\emph{Local omissions.}
In either experiment the unweighted mass of a word $u$ on
$[A,C)$ differs from $p_{A,C}(u)$ by a relative error at most
$CP_u/n$. Indeed for the part $v$ run on the grid,
\eqref{eq:grid} gives $n_0/(CP_v)$ open outputs up to an
absolute error of one. Hence the relative error is at most
$CP_v/n_0\le CP_u/n$, since $r$ divides the product of the
independent prefix in the second experiment.

Under the count conditions $P_u\le e^{0.44L}$. Indeed the log
product is at most $1.30t^2$ in the first comparison. For all
others, including the final segment $[Y_*,X)$, it is at most
$1.30(W+\log D)x\le1.30(1/3+1/1000+o(1))L$. Hence $CP_u/n\le e^{-0.45L}$
for large $N$, since $C\le X\le e^{0.001L}$.
If the restrictions for this comparison discard probability
$\delta'$ under $\Pr_*$, each experiment retains mass at least
$1-\delta'-e^{-0.45L}$. Restoring the omitted words after
weighting thus costs at most $\delta'+e^{-0.45L}$ per experiment.

\smallskip\noindent\emph{Sampling the residue densities.}
For a fixed retained count record and $G$ let $F$ be the
difference of the two residue densities at $C$ as in
\eqref{eq:first} or \eqref{eq:next}, and put $n'=n/G$.
The difference in the weighted masses at
each $0<m'<n'/C$ equals
\begin{equation}\label{eq:sampling}
                      (C/n')F(m'/n').
\end{equation}
Indeed the grid part $v$ contributes the class of height
$B_v$ in \eqref{eq:class}, with $(C/n')p_{A',C}(v)B_v=A'/n_0$.
Both sides include $\omega(P_u)$ and, in the second experiment,
the probability of the independent prefix. All periods are
coprime to $n'$.

For a finite complex sum $F=\sum_i c_i\rho_{M_i,z_i}$ with
$(M_i,n')=1$ one has
\begin{equation}\label{eq:sample-bound}
 \left|\sum_{0<m'<n'/C}|F(m'/n')|^2-\frac{n'}C\|F\|_2^2\right|
                      \le\left(\sum_i|c_i|M_i\right)^2 .
\end{equation}
Indeed $\rho_{M_i,z_i}\rho_{M_j,z_j}/(M_i M_j)$ is zero
or the indicator of one class modulo $[M_i,M_j]$. Multiplication
by $n'$ preserves compatibility and the modulus. Each class count
differs from its expected value by at most one, so expanding
the square gives \eqref{eq:sample-bound}.

Write $p(F)=\sum_i|c_i|$ with one term per retained word per
experiment. These masses sum to at most two over all records
and $G$. In the first experiment $M_i=P_u/G$. In the second,
for an independent prefix $w$ removing $r$,
$M_i=P_v/(G/r)=(P_u/G)(r/P_w)$. Hence $M_i\le e^{0.44L}/G$
in both. By Cauchy--Schwarz and \eqref{eq:sample-bound},
\[
 \begin{aligned}
 \frac C{n'}\sum_{0<m'<n'/C}|F(m'/n')|
 &\le \left(\frac C{n'}\sum_{0<m'<n'/C}|F(m'/n')|^2\right)^{1/2}\\
 &\le \|F\|_2+\sqrt{\frac{CG}{n}}\,\frac{e^{0.44L}}G p(F)
 \le \|F\|_2+e^{-0.005L} p(F).
 \end{aligned}
\]
Summing, using \eqref{eq:first} or \eqref{eq:next}, and removing
all local restrictions, gives total error
$O(e^{-ct}+e^{-0.033W})$ for each grid comparison.

\begin{proof}[Completion of the weighted comparison]
Let $\mathcal L_Y$ be the weighted measure on $(\mathbf J_D(X),G_M)$
obtained by drawing an independent prefix on $[1,Y)$ and
running the algorithm on $[Y,X)$ from the resulting open
grid with the above masses. Keep only open outputs at $X$,
without renormalizing. Thus $\mathcal L_1$ is the weighted grid
measure restricted to open outputs. For $\omega=1$ all the
$\mathcal L_Y$ are subprobability measures.

For each triple compare $\mathcal L_A$ and $\mathcal L_Y$
by fixing the independent prefix below $A$. If it removes more
than $e^{0.09L}$, bound each continuation by one in absolute
mass. Such prefixes have probability at most $e^{-L/(1000S)}$
by \eqref{eq:budget-tail}. Otherwise the entering denominator
is at least $e^{0.90L}$, so apply the comparison on $[A,C)$.
Appending the steps on $[C,X)$ and dropping the numerator
can only decrease the sum of absolute differences. Indeed the
state at $C$ determines the continuation, the extra weight has
modulus one and openness at $X$ implies openness at $C$.
The second experiment extends the prefix to $Y$ with exactly
the law \eqref{eq:law}. Average over the prefixes.

Finally compare $\mathcal L_{Y_*}$ directly with the weighted
independent law using the local word estimate on $[Y_*,X)$
and the same prefix argument. The upper count restriction costs
$O(e^{-0.033W})$. Summing over $O(L)$ comparisons gives
\[
             O\big(L e^{-ct}+L e^{-0.033W}+L e^{-L/(1000S)}\big).
\]
Here $W\ge32S$, so $L e^{-0.033W}\le e^{-0.001W}$. Since
$t\gg W\gg L/x$ and $x>2t$, the error is $O(e^{-cL/x})$.
With $\omega=1$ this bounds the missing grid mass by subtraction
from one. It includes every termination below $X$ and bounds
the cost of restoring the omissions for every $\omega$.
\end{proof}

\subsection{Recovering the original gcd}\label{sec:mobius}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:comparison}]
Write $b=N/M$. We need the record with
$G(X)=(N,P_u)$ even on the grid of denominator $M$.
For each $p^e\parallel b$ with $e\ge1$ let $a=v_p(M)$ and put
$i_p=\min(e,\max(0,v_p(P_u)-a))$. Then
\[
                     G(X)=G_M\prod_{p\mid b}p^{i_p}.
\]
Test the record against a function of modulus at most one,
recovering one prime at a time. If $v_p(G_M)<a$ then $i_p=0$.
Otherwise, with the other arguments of the test $f$ fixed,
\[
 f(i_p)=f(e)+\sum_{i=0}^{e-1}(f(i)-f(e))\one_{v_p(P_u)=a+i}.
\]
Choose an integer $q>\max\{a+e,\sum_{1\le d<X}v_p(d)\}$.
Each digit occurs at most once, so $v_p(P_u)$ and $a+i$ both
lie in $[0,q)$. Fourier orthogonality gives
\[
 \one_{v_p(P_u)=a+i}=\frac1q\sum_{j=0}^{q-1}
            e\big((v_p(P_u)-a-i)j/q\big).
\]
The phase in $v_p(P_u)$ simply multiplies $\omega(p)$ by $e(j/q)$.
Since $|f(i)-f(e)|\le2$, each prime costs at most $2e+1$, giving
$\prod_{p^e\parallel b}(2e+1)=\tau(b^2)$.
Hence for $b\le e^{0.01L}$
the laws of $(\mathbf J_D(X),G(X))$ on the grid of denominator
$N/b$ and under $\Pr_*$ differ by $O(\tau(b^2)e^{-cL/x})$.

For $h\mid N$ the indicator of $(m,N)=h$ is
$\sum_{d\mid N/h}\mu(d)\one_{hd\mid m}$. The grid with $hd\mid m$
has mass $1/(hd)$ and the digits of the grid of denominator
$N/(hd)$, since the ratio is unchanged. Apply the last bound
with $b=hd$, using the trivial bound two for larger $b$.
Summing over $h$, the joint error in the theorem is
\[
 \ll e^{-cL/x}\sum_{b\mid N}\frac{\tau(b)\tau(b^2)}b
         +\sum_{\substack{b\mid N\\ b>e^{0.01L}}}\frac{\tau(b)}b
 \ll S^6 e^{-cL/x}+e^{-0.01L+o(L)} .
\]
For the first sum the local factors are $1+6/p+O(1/p^2)$.
For the second use $\tau(N)=e^{o(L)}$.
To condition on coprime numerators, restrict to $h=1$ and
multiply by $N/\ph(N)\ll S$. The termination bound at $M=N$
transfers to coprime numerators by the same factor. Since
$L/x\ge96 S$, all the estimates hold with a common $c_0>0$.
\end{proof}

\section*{Verification and use of AI tools}
The Lean~4 supplement at \url{https://github.com/jasondavies/pierce-length-mean}
proves Theorems~\ref{thm:main} and~\ref{thm:comparison} from \eqref{eq:division}.
In the \texttt{verification/} directory, \texttt{PierceResults.lean}
states the results on both grids and \texttt{README.md} indexes
the proofs by theorem and equation number.

Jason Davies initiated and directed the investigation. GPT-6.3-Astra
(OpenAI Codex) developed the argument and its Lean formalization,
wrote most of the manuscript and ran the computational checks.

\end{document}